\documentclass{amsart}
\usepackage{amssymb}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\begin{document}

\title[Averages of incomplete Sali\'e sums]{A counterexample to a conjecture on averages of incomplete Sali\'e sums}
\author[Y. Ding]{Yuchen Ding}
\address[Yuchen Ding]{School of Mathematics, Yangzhou University, Yangzhou 225002, People's Republic of China\newline
HUN-REN Alfr\'ed R\'enyi Institute of Mathematics, Budapest, Pf.\ 127, H-1364, Hungary}
\email{ycding@yzu.edu.cn}

\author[H. Li]{Huixi Li}
\address[Huixi Li]{School of Mathematical Sciences and LPMC, Nankai University, Tianjin 300071, People's Republic of China}
\email{lihuixi@nankai.edu.cn}

\author[Z. Zhang]{Zihan Zhang}
\address[Zihan Zhang]{School of Mathematical Sciences and LPMC, Nankai University, Tianjin 300071, People's Republic of China}
\email{2211056@mail.nankai.edu.cn}

\hypersetup{pdftitle={A counterexample to a conjecture on averages of incomplete Salie sums},pdfauthor={Yuchen Ding, Huixi Li and Zihan Zhang}}
\date{}

\begin{abstract}
We disprove a conjecture of Friedlander and Iwaniec on averages of
incomplete Sali\'e sums. We obtain a formula with an explicit main term,
also in the presence of an additive twist.
\end{abstract}
\maketitle

\section{Introduction}

Let \(\|t\|\) denote the distance from \(t\) to the nearest integer.
Heilbronn~\cite{Heilbronn} proved that, for every real \(\theta\) and every
\(\varepsilon>0\), there are infinitely many positive integers \(n\) such
that \(\|n^2\theta\|\ll_\varepsilon n^{-1/2+\varepsilon}\).
Friedlander and Iwaniec~\cite{FI} related this problem to a conjecture
\((\mathrm C)\) on twisted incomplete Kloosterman sums. Its
trivial-character case originates in Hooley's hypothesis
\(R^*\)~\cite{Hooley}.
Under a weaker conjecture \((\mathrm C^*)\) on incomplete Sali\'e sums,
they obtained the exponent \(2/3\) in place of \(1/2\).
Zaharescu~\cite{Zaharescu} later proved this bound unconditionally.

We now describe the incomplete Sali\'e sums occurring in
\((\mathrm C^*)\). We restrict ourselves to the case of an odd prime
modulus \(p\). Put \(e(t)=\exp(2\pi i t)\) and \(e_m(t)=e(t/m)\).
For positive integers \(a,H\) with \(p\nmid a\) and \(H<p\), and
an integer \(k\), let
\begin{equation*}
 T_a(H,k;p)=\sum_{h=1}^{H}\left(\frac{h}{p}\right)e_p(ak^2\bar h),
\end{equation*}
where \(\left(\frac{\cdot}{p}\right)\) is the Legendre symbol and
\(h\bar h\equiv1\pmod p\).

Friedlander and Iwaniec~\cite[p.~339]{FI} observed that a further
saving on averaging over \(k\) would give the exponent \(1\), up to
\(\varepsilon\). For this purpose they proposed conjecture
\((\mathrm C^{**})\). For a positive integer \(K\), put
\begin{equation}\label{eq:def}
 S_a(H,K;p)=\sum_{k=0}^{K-1}T_a(H,k;p)
 =\sum_{h=1}^{H}\left(\frac{h}{p}\right)
             \sum_{k=0}^{K-1}e_p(a\bar h k^2).
\end{equation}
For \(a\ge2\), the conjecture asserts that
\begin{equation}\label{eq:fi}
 |S_a(H,K;p)|\ll_\varepsilon p^\varepsilon
 \left(\sqrt{HK}+H^{3/4}+K+\frac{HK+K^2}{\sqrt p}\right)
\end{equation}
for every \(\varepsilon>0\). As Friedlander and Iwaniec~\cite[p.~339]{FI}
observed, \(HK/\sqrt p\) gives the correct order of magnitude when
\(p\mid K\), and \(K\) gives the correct order when \(H=1\) and
\(1\le K\le\tfrac12\sqrt{p/a}\).

In this paper, we show that \eqref{eq:fi} is false. Take
\(a=4\), \(H=\lfloor p^{1/3}\rfloor\), and
\(K=\lfloor\sqrt p\rfloor\). We prove that
\begin{equation}\label{eq:explicit}
 S_4(H,K;p)=\biggl(1-i\left(\frac{-1}{p}\right)\biggr)p^{2/3}
             +O(p^{1/2}).
\end{equation}
The main term has absolute value \(\sqrt2\,p^{2/3}\), whereas
\eqref{eq:fi} gives \(O_\varepsilon(p^{1/2+\varepsilon})\).
Thus \eqref{eq:explicit} contradicts \eqref{eq:fi} for any fixed
\(0<\varepsilon<1/6\).

Chan~\cite[Conjectures~4.1 and~4.2]{Chan06} restated
\((\mathrm C^{**})\) and proposed the same bound after inserting
\(e(\lambda h+\mu k)\), where \(\lambda,\mu\) are arbitrary real numbers.
Taking \(\lambda=\mu=0\), we see that \eqref{eq:explicit} also disproves
these conjectures. Under the twisted conjecture, Chan obtained bounds
for almost squares and proved that, for every \(\varepsilon>0\), each interval
\([x,x+C_\varepsilon x^{1/5+\varepsilon}]\), \(x\ge1\), contains a sum
of two squares~\cite[Theorems~1.4 and~1.5]{Chan06}.
He also applied the conjecture to the distance between arithmetic
progressions and perfect squares~\cite{Chan11,ChanPre}.
The one-variable conjecture \((\mathrm C^*)\) has a separate application
to the large sieve for square moduli. For odd moduli, it suffices for
Proposition~4.3 of Baier~\cite[\S2.2 and Remark~4.4]{Baier}.

For comparison, Bambah and Chowla~\cite{BC} proved that the gaps between
consecutive sums of two squares near \(x\) are \(O(x^{1/4})\).
Uchiyama~\cite[Theorem~1]{Uchiyama} showed that
\((n,n+2\sqrt2\,n^{1/4})\) contains a sum of two nonzero squares for
every integer \(n\ge1\). Under a hypothesis on fractional parts,
Shiu~\cite[Theorem~1]{Shiu} obtained a sum of two squares in
\([n,n+\eta n^{1/4})\) for every fixed \(\eta>0\) and all sufficiently
large \(n\).

We shall prove a more general formula. For real \(\lambda\), define
\[
 S_a(H,K;p,\lambda)
 =\sum_{h=1}^{H}e(\lambda h)\left(\frac{h}{p}\right)
     \sum_{k=0}^{K-1}e_p(a\bar h k^2).
\]
For an integer \(r\) and a real number \(z\), put
\begin{align*}
 N_{a,p}(r)&=\#\{x\bmod 2a:\ px^2+r\equiv0\pmod{4a}\},\\
 \Phi(z)&=\int_0^1t^{-1/2}e(zt)\,dt
          =2\int_0^1e(zu^2)\,du.
\end{align*}
The congruence defining \(N_{a,p}(r)\) depends only on \(x\bmod2a\),
since \((x+2a)^2-x^2\) is divisible by \(4a\).
Let \(\epsilon_p=1\) if \(p\equiv1\pmod4\), and
\(\epsilon_p=i\) if \(p\equiv3\pmod4\).

\begin{theorem}\label{thm:main}
Fix a positive integer \(a\). Let \(p\nmid a\) be an odd prime, and let
\(H,K\) be positive integers with \(H<p\). For real \(\lambda\), let \(r\)
be a nearest integer to \(4a\lambda\) and set
\(\delta=\lambda-r/(4a)\). Then
\begin{align}
 S_a(H,K;p,\lambda)
 &=\frac{e(-1/8)\epsilon_p}{\sqrt{2a}}\left(\frac{a}{p}\right)
     N_{a,p}(r)K\sqrt H\,\Phi(H\delta)\notag\\
 &\hspace{2em}{}+O_a\!\left(K+H^{3/2}+K^2/\sqrt p\right),
 \label{eq:twist}
\end{align}
where the implied constant depends only on \(a\).
\end{theorem}

We also have
\begin{equation}\label{eq:profile}
 |\Phi(z)|\asymp(1+|z|)^{-1/2}\qquad(z\in\mathbb R),
\end{equation}
with absolute implied constants. This follows from the Fresnel estimate
in Fiedler, Jurkat, and K\"orner~\cite[p.~134, (8)--(9)]{FJK}.
We include a direct proof in Section~\ref{sec:proof}.
Thus \(N_{a,p}(r)\) determines whether the main term in
\eqref{eq:twist} is present near \(\lambda=r/(4a)\).

\begin{corollary}\label{cor:mean}
Under the hypotheses of Theorem~\ref{thm:main}, write \(a=sd^2\) with
\(s\) squarefree. Then
\begin{equation}\label{eq:untwisted}
 S_a(H,K;p)=e(-1/8)\epsilon_p\left(\frac{a}{p}\right)
             \sqrt{2/s}\,K\sqrt H
             +O_a\!\left(K+H^{3/2}+K^2/\sqrt p\right).
\end{equation}
\end{corollary}

In particular,
\( |S_a(H,K;p)|\sim\sqrt{2/s}\,K\sqrt H\) as \(H\to\infty\),
provided that \(H=o(K)\) and \(K=o(\sqrt{pH})\).
For a nonzero twist, the main term may vanish. For example, take
\(H=\lfloor p^{1/3}\rfloor\) and \(K=\lfloor\sqrt p\rfloor\).
If \(p\equiv1\pmod{16}\), then
\begin{align*}
 S_4(H,K;p,-1/16)&=(1-i)p^{2/3}+O(p^{1/2}),\\
 S_4(H,K;p,1/16)&=O(p^{1/2}).
\end{align*}
Indeed, among the classes modulo \(8\), exactly \(1\) and \(7\)
have square \(1\pmod{16}\), and none has square \(-1\pmod{16}\).
Hence \(N_{4,p}(-1)=2\) and \(N_{4,p}(1)=0\), and the formulas
follow from Theorem~\ref{thm:main} and \(\Phi(0)=2\).

\begin{corollary}\label{cor:max}
Under the hypotheses of Theorem~\ref{thm:main}, if
\(H\le K\le\sqrt{pH}\), then
\[
 \max_{1\le U\le H,\ 1\le V\le K}|S_a(U,V;p)|\asymp_a K\sqrt H.
\]
\end{corollary}

When \(H\) and \(K\) have comparable size, the error in
\eqref{eq:untwisted} need not be smaller than the main term.
Corollary~\ref{cor:max} still gives the order of the maximum over
initial rectangles. In particular, this order is \(H^{3/2}\) when
\(H=K\le\sqrt p\).

We briefly compare our formula with earlier averages of Sali\'e sums.
Duke, Friedlander, and Iwaniec~\cite[Theorem~4]{DFI}, with the
correction in~\cite[parts (A) and (B)]{DFIcorr}, and
Louvel~\cite[Theorem~1.1]{Louvel} obtained main terms by averaging
over the modulus. Here the modulus is fixed. For \(2\le K\le p\),
the terms with \(k\ne0\) in our sum are also a special case of the
weighted sums in Bag and Shparlinski~\cite[Theorem~3.1]{BS}.
The correspondence is \(s=2\),
\(\mathcal X=\{\bar h:1\le h\le H\}\),
\(\mathcal Y=\{1,\ldots,K-1\}\), and
\(\alpha_{\bar h}=\left(\frac{h}{p}\right)e(\lambda h)\).
Their result gives an upper bound for arbitrary outer weights,
whereas \eqref{eq:twist} gives a main term for the weight considered here.

Other results at a fixed modulus use Sali\'e's evaluation~\cite{Salie}
of the complete sum in terms of modular square roots.
These include the twisted moments in~\cite{DZ,SSZ}, the bilinear
estimates in~\cite{DKSZ,KSSZ}, and the shifted sums in~\cite{SX}.

Our proof uses two formulas for the inner sum in \eqref{eq:def}.
Additive reciprocity separates a periodic quadratic factor from
\(e(ak^2/(hp))\). We estimate its incomplete period by a lemma of
Fiedler, Jurkat, and K\"orner~\cite[Lemma~4]{FJK}, and evaluate its
mean by the Landsberg--Schaar relation~\cite{Moore}.
The resulting sum over \(h\) contains finitely many additive characters.
At \(\lambda=r/(4a)\), exactly \(N_{a,p}(r)\) of these characters
are constant.
We prove the two formulas in Section~\ref{sec:lemmas} and the main
results in Section~\ref{sec:proof}.

\section{The mean of a row}\label{sec:lemmas}

For integers \(b\) and \(m\ge1\), let
\[
 G(b;m)=\sum_{j\bmod m}e_m(bj^2).
\]
In particular, \(G(b;1)=1\). We first replace each inner sum by
its quadratic mean. The required bound for the incomplete period
is due to Fiedler, Jurkat, and K\"orner~\cite[Lemma~4]{FJK}.

\begin{lemma}\label{lem:rows}
Let \(a\) be a positive integer and \(p\nmid a\) an odd prime.
Suppose that \(H,K\) are positive integers with \(H<p\).
Then, uniformly for real \(\lambda\),
\begin{equation}\label{eq:rows}
 S_a(H,K;p,\lambda)
 =K\sum_{h=1}^H e(\lambda h)\left(\frac{h}{p}\right)
     \frac{G(-ap;h)}{h}
 +O_a\!\left(K+H^{3/2}+K^2/\sqrt p\right).
\end{equation}
\end{lemma}

\begin{proof}
Fix \(2\le h\le H\), and choose an integer \(u\) such that
\(pu\equiv1\pmod h\). Since \(h\bar h+pu\equiv1\pmod{hp}\), we have
\[
 e_p(a\bar h k^2)=e_h(-au k^2)f_h(k),
 \qquad f_h(t)=e\!\left(\frac{at^2}{hp}\right).
\]
The first factor is periodic in \(k\) with period \(h\).
Multiplication by \(p\) permutes the classes modulo \(h\), so
\[
 \sum_{k\bmod h}e_h(-au k^2)
 =\sum_{j\bmod h}e_h(-au p^2j^2)=G(-ap;h).
\]
The last equality uses \(up\equiv1\pmod h\).
Thus the mean of this periodic sequence is
\(c_h=G(-ap;h)/h\).

We claim that, for every integer \(1\le T\le h\),
\begin{equation}\label{eq:fjk}
 \left|\sum_{k=0}^{T-1}e_h(-au k^2)\right|\ll_a\sqrt h.
\end{equation}
Write \(g=\gcd(2a,h)\), \(q=h/g\), and \(b=-2au/g\).
Then \(\gcd(b,q)=1\), since \(\gcd(u,h)=1\), and
\(e_h(-au k^2)=\exp(\pi i b k^2/q)\).
For \(q>1\), Lemma~4 of Fiedler, Jurkat, and
K\"orner~\cite[p.~138]{FJK} gives
\[
 \left|\sum_{k=0}^{T-1}\exp(\pi i b k^2/q)\right|
 \ll T/\sqrt q+\sqrt q
 \le(\sqrt{2a}+1)\sqrt h.
\]
Here we apply their lemma with \(N=T\) and \(\theta=0\).
Their half-weight convention on \([0,T]\) changes the sum over
\(0\le k<T\) by at most \(1\). If \(q=1\), then \(h\mid2a\), and the trivial bound
\(T\le h\le\sqrt{2a}\sqrt h\) gives the same conclusion.
This proves \eqref{eq:fjk}.

Taking \(T=h\), we obtain \(|c_h|\ll_a h^{-1/2}\).
For an integer \(T\ge0\), put
\[
 A_h(T)=\sum_{k=0}^{T-1}\bigl(e_h(-au k^2)-c_h\bigr).
\]
Every complete period in this sum is zero. The remaining period
has length less than \(h\), and \eqref{eq:fjk} gives
\[
 |A_h(T)|\ll_a\sqrt h+h|c_h|\ll_a\sqrt h
\]
for all \(T\).
Discrete partial summation now gives
\begin{align*}
 &\sum_{k=0}^{K-1}\bigl(e_h(-au k^2)-c_h\bigr)f_h(k)\\
 &\qquad=A_h(K)f_h(K-1)
       +\sum_{j=1}^{K-1}A_h(j)\bigl(f_h(j-1)-f_h(j)\bigr).
\end{align*}
Since
\[
 |f_h'(t)|=\frac{4\pi at}{hp},
 \qquad \int_0^K|f_h'(t)|\,dt=\frac{2\pi aK^2}{hp},
\]
the absolute value of the last expression is
\[
 \ll_a\sqrt h\left(1+\int_0^K|f_h'(t)|\,dt\right)
 \ll_a\sqrt h+\frac{K^2}{p\sqrt h}.
\]
Consequently,
\[
 \sum_{k=0}^{K-1}e_p(a\bar h k^2)
 =c_h\sum_{k=0}^{K-1}f_h(k)
   +O_a\!\left(\sqrt h+\frac{K^2}{p\sqrt h}\right).
\]
Summing the errors over \(2\le h\le H\), we use
\[
 \sum_{h=2}^H\left(\sqrt h+\frac{K^2}{p\sqrt h}\right)
 \ll H^{3/2}+\frac{K^2\sqrt H}{p}
 \ll H^{3/2}+\frac{K^2}{\sqrt p},
\]
since \(H<p\).

It remains to replace \(f_h(k)\) by \(1\) in the main term.
For \(0\le k<K\), we have
\[
 |f_h(k)-1|\ll_a\min\left(1,\frac{K^2}{ph}\right).
\]
Put \(Y=K^2/p\). The total error in this replacement is at most
a constant depending only on \(a\) times
\[
 K\sum_{h\ge1}h^{-1/2}\min(1,Y/h).
\]
If \(Y\ge1\), then
\begin{align*}
 K\sum_{h\ge1}h^{-1/2}\min(1,Y/h)
 &\le K\sum_{h\le Y}h^{-1/2}
       +KY\sum_{h>Y}h^{-3/2}\\
 &\ll K\sqrt Y=K^2/\sqrt p.
\end{align*}
If \(0<Y<1\), the same expression is
\[
 KY\sum_{h\ge1}h^{-3/2}\ll KY\le K\sqrt Y=K^2/\sqrt p.
\]
Finally, for \(h=1\) we use
\[
 \left|\sum_{k=0}^{K-1}e_p(ak^2)-K\right|\le2K.
\]
Multiplying the rows by
\(e(\lambda h)\left(\frac{h}{p}\right)\), whose absolute value is \(1\),
and combining these estimates proves \eqref{eq:rows}.
\end{proof}

We next evaluate the coefficient in \eqref{eq:rows} by quadratic
reciprocity.

\begin{lemma}\label{lem:gauss}
For \(1\le h<p\), with \(a,p\) as in Theorem~\ref{thm:main},
\begin{equation}\label{eq:spectrum}
 \left(\frac{h}{p}\right)\frac{G(-ap;h)}{\sqrt h}
 =\frac{e(-1/8)\epsilon_p}{\sqrt{2a}}\left(\frac{a}{p}\right)
     \sum_{x\bmod 2a}e\!\left(\frac{phx^2}{4a}\right).
\end{equation}
\end{lemma}

\begin{proof}
Since \(\gcd(p,h)=1\), the integers \(hv+pw\), with \(v\bmod p\)
and \(w\bmod h\), run through all classes modulo \(ph\).
Expanding the square, we obtain
\begin{align*}
 G(-a;ph)
 &=\sum_{v\bmod p}\sum_{w\bmod h}
       e_{ph}\bigl(-a(hv+pw)^2\bigr)\\
 &=G(-ah;p)G(-ap;h)\\
 &=\left(\frac{h}{p}\right)G(-a;p)G(-ap;h).
\end{align*}
The cross term in the exponent is an integer.
The last equality follows from the evaluation of a quadratic
Gauss sum modulo \(p\).

For positive integers \(n,a\), the Landsberg--Schaar relation, in
the conjugate form of the opening identity in Moore~\cite{Moore}, is
\[
 \frac{G(-a;n)}{\sqrt n}
 =\frac{e(-1/8)}{\sqrt{2a}}
     \sum_{x\bmod2a}e\!\left(\frac{nx^2}{4a}\right).
\]
Apply this with \(n=ph\). By the preceding factorization,
\[
 \left(\frac{h}{p}\right)\frac{G(-ap;h)}{\sqrt h}
 =\frac{G(-a;ph)/\sqrt{ph}}{G(-a;p)/\sqrt p}.
\]
Now
\[
 \frac{G(-a;p)}{\sqrt p}
 =\epsilon_p\left(\frac{-a}{p}\right),
 \qquad
 \frac1{\epsilon_p\left(\frac{-a}{p}\right)}
 =\epsilon_p\left(\frac{a}{p}\right),
\]
where the second identity uses
\(\epsilon_p^2=\left(\frac{-1}{p}\right)\).
Substitution gives \eqref{eq:spectrum}.
\end{proof}

\section{Proof of the main results}\label{sec:proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Substituting \eqref{eq:spectrum} into \eqref{eq:rows}, we obtain
\begin{align*}
 S_a(H,K;p,\lambda)
 &=\frac{e(-1/8)\epsilon_p}{\sqrt{2a}}\left(\frac{a}{p}\right)K
   \sum_{x\bmod2a}\sum_{h=1}^H h^{-1/2}
       e\!\left(h\left(\delta+\frac{r+px^2}{4a}\right)\right)\\
 &\hspace{2em}{}+O_a\!\left(K+H^{3/2}+K^2/\sqrt p\right).
\end{align*}
If \(4a\mid r+px^2\), the inner sum is
\(\sum_{h=1}^Hh^{-1/2}e(\delta h)\).
There are exactly \(N_{a,p}(r)\) such classes \(x\bmod2a\).

For every other class, put
\(\theta_x=\delta+(r+px^2)/(4a)\). The choice of \(r\) gives
\(|\delta|\le1/(8a)\), and hence
\[
 \|\theta_x\|
 \ge\left\|\frac{r+px^2}{4a}\right\|-|\delta|
 \ge\frac1{4a}-\frac1{8a}=\frac1{8a}.
\]
The geometric sum
\(A_x(y)=\sum_{1\le h\le y}e(\theta_xh)\) is therefore \(O_a(1)\),
uniformly for \(y\ge1\). Partial summation gives
\[
 \sum_{h=1}^Hh^{-1/2}e(\theta_xh)
 =\frac{A_x(H)}{\sqrt H}
   +\frac12\int_1^H A_x(t)t^{-3/2}\,dt
 \ll_a1.
\]
As there are at most \(2a\) classes, their total contribution is
\(O_a(K)\).

We now estimate the sum with frequency \(\delta\). Put
\[
 A(y)=\sum_{1\le h\le y}e(\delta h),
 \qquad I(y)=\int_0^y e(\delta t)\,dt.
\]
For an integer \(y\ge1\) and \(\delta\ne0\), the geometric sum gives
\[
 A(y)-I(y)
 =(e(\delta y)-1)
   \left(\frac{e(\delta)}{e(\delta)-1}
         -\frac1{2\pi i\delta}\right)=O(1).
\]
The expression in parentheses has a removable singularity at
\(\delta=0\) and is bounded on \([-1/8,1/8]\).
For \(\delta=0\), the difference is zero at integer \(y\).
For real \(y\ge1\), replacing \(y\) by \(\lfloor y\rfloor\)
changes \(I(y)\) by at most \(1\). Thus \(A(y)=I(y)+O(1)\)
throughout the required range.

Another partial summation gives
\begin{align*}
 \sum_{h=1}^Hh^{-1/2}e(\delta h)
 &=\frac{A(H)}{\sqrt H}
   +\frac12\int_1^H A(t)t^{-3/2}\,dt\\
 &=\frac{I(H)}{\sqrt H}
   +\frac12\int_1^H I(t)t^{-3/2}\,dt+O(1)\\
 &=\int_1^H t^{-1/2}e(\delta t)\,dt+I(1)+O(1)\\
 &=\int_0^H t^{-1/2}e(\delta t)\,dt+O(1)\\
 &=\sqrt H\,\Phi(H\delta)+O(1).
\end{align*}
Here the second line uses
\(H^{-1/2}+\int_1^H t^{-3/2}\,dt\ll1\).
The third follows by integration by parts. The fourth uses
\(|I(1)|\le1\) and \(\int_0^1t^{-1/2}\,dt=2\).
Combining the two types of classes proves \eqref{eq:twist}.
All estimates hold when \(|\delta|=1/(8a)\), so either nearest
integer may be chosen in the case of a tie.
\end{proof}

\begin{proof}[Proof of \eqref{eq:profile}]
For \(|z|\le1\), the integral defining \(\Phi\) has absolute value
at most \(2\). For \(|z|\ge1\), split the integral at \(|z|^{-1}\).
The first part is \(O(|z|^{-1/2})\), and integration by parts gives
\begin{align*}
 \int_{|z|^{-1}}^1 t^{-1/2}e(zt)\,dt
 &=\left[\frac{t^{-1/2}e(zt)}{2\pi iz}\right]_{|z|^{-1}}^1
   +\frac1{4\pi iz}\int_{|z|^{-1}}^1t^{-3/2}e(zt)\,dt\\
 &\ll |z|^{-1/2}.
\end{align*}
This proves the upper bound.

For the lower bound, let \(z>0\) and put \(T=2\pi z\). Then
\[
 \operatorname{Im}\Phi(z)=T^{-1/2}\int_0^T u^{-1/2}\sin u\,du.
\]
For every integer \(j\ge0\), pairing the two half-periods gives
\begin{align*}
 &\int_{2\pi j}^{2\pi(j+1)}u^{-1/2}\sin u\,du\\
 &\qquad=\int_0^\pi
  \left(\frac1{\sqrt{2\pi j+v}}-
        \frac1{\sqrt{2\pi j+\pi+v}}\right)\sin v\,dv>0.
\end{align*}
Within each period, the integral from its left endpoint first
increases and then decreases to a positive value. It is therefore
positive at every interior point. It follows that
\begin{align*}
 \int_0^T u^{-1/2}\sin u\,du&>0 &&(T>0),\\
 \int_0^T u^{-1/2}\sin u\,du
 &\ge\int_0^{2\pi}u^{-1/2}\sin u\,du>0 &&(T\ge2\pi).
\end{align*}
The second inequality gives \(|\Phi(z)|\gg z^{-1/2}\) for \(z\ge1\).
Also, \(\Phi(z)\ne0\) for \(z>0\). Since
\(\Phi(-z)=\overline{\Phi(z)}\) and \(\Phi(0)=2\), the function
does not vanish on \([-1,1]\). Its continuity gives a positive
lower bound there. The same conjugation identity treats \(z<0\),
and proves \eqref{eq:profile}.
\end{proof}

Suppose that \(H\to\infty\), \(H=o(K)\), and
\(K=o(\sqrt{pH})\). Dividing the error in \eqref{eq:twist} by
\(K\sqrt H\), we obtain
\[
 O_a\!\left(H^{-1/2}+H/K+K/\sqrt{pH}\right)=o(1).
\]
For any fixed \(C>0\), \eqref{eq:profile} therefore shows that
\(|S_a(H,K;p,\lambda)|\asymp_{a,C}K\sqrt H\) whenever
\(N_{a,p}(r)>0\) and \(|\delta|\le C/H\).
If \(N_{a,p}(r)=0\), or if \(H|\delta|\to\infty\), the sum is
\(o(K\sqrt H)\). Also, when \(H^{3/2}\le K\), the error in
\eqref{eq:twist} is \(O_a(K+K^2/\sqrt p)\), uniformly in \(\lambda\).

\begin{proof}[Proof of Corollary~\ref{cor:mean}]
Set \(\lambda=0\), so that \(r=\delta=0\). We first count
\(N_{a,p}(0)\). Since \(\gcd(p,4a)=1\) and \(a=sd^2\), the
congruence \(px^2\equiv0\pmod{4a}\) is equivalent to
\(4sd^2\mid x^2\). The latter first gives \(2d\mid x\).
Writing \(x=2dy\), the remaining condition is \(s\mid y^2\).
Since \(s\) is squarefree, this is equivalent to \(s\mid y\).
Thus the solutions are exactly the multiples of \(2sd\).
There are \(d\) such classes modulo \(2a=2sd^2\), so
\(N_{a,p}(0)=d\). Now \(\Phi(0)=2\), and
\[
 \frac{2d}{\sqrt{2a}}=\sqrt{2/s}.
\]
Formula \eqref{eq:untwisted} follows from Theorem~\ref{thm:main}.
\end{proof}

We now deduce \eqref{eq:explicit}. For \(a=4\), we have
\(s=1\), \(\left(\frac4p\right)=1\), and
\[
 \sqrt2\,e(-1/8)\epsilon_p
 =\begin{cases}1-i,&p\equiv1\pmod4,\\1+i,&p\equiv3\pmod4\end{cases}
 =1-i\left(\frac{-1}{p}\right).
\]
For \(H=\lfloor p^{1/3}\rfloor\) and \(K=\lfloor\sqrt p\rfloor\),
\[
 \sqrt H=p^{1/6}+O(p^{-1/6}),
 \qquad K\sqrt H=p^{2/3}+O(p^{1/3}),
\]
and
\[
 K+H^{3/2}+K^2/\sqrt p\ll p^{1/2}.
\]
Substituting these estimates into \eqref{eq:untwisted} gives
\eqref{eq:explicit}. More generally, for any fixed \(a=sd^2\),
the same choice of \(H,K\) gives
\[
 |S_a(H,K;p)|=\sqrt{2/s}\,p^{2/3}+O_a(p^{1/2}).
\]

\begin{proof}[Proof of Corollary~\ref{cor:max}]
For \(1\le U\le H\) and \(1\le V\le K\),
\eqref{eq:rows} and \eqref{eq:spectrum} give
\[
 |S_a(U,V;p)|\ll_a V\sqrt U+U^{3/2}+V^2/\sqrt p.
\]
Here the error term \(V\) is absorbed by \(V\sqrt U\).
The first term is at most \(K\sqrt H\). Also,
\[
 U^{3/2}\le H^{3/2}\le K\sqrt H,
 \qquad V^2/\sqrt p\le K^2/\sqrt p\le K\sqrt H.
\]
This proves the upper bound.

For the lower bound, write \(a=sd^2\) as before and put
\(c_a=\sqrt{2/s}>0\). By \eqref{eq:untwisted}, there is a constant
\(C_a>0\) such that
\[
 |S_a(U,V;p)|\ge c_aV\sqrt U
       -C_a\bigl(V+U^{3/2}+V^2/\sqrt p\bigr).
\]
Choose \(0<t<1\), depending only on \(a\), so that
\(C_a(2+\sqrt2)t\le c_a/4\), and set
\[
 U=\lfloor t^4H\rfloor,
 \qquad V=\lfloor t^3K\rfloor.
\]
If \(t^4H\ge2\), then \(K\ge H\) implies \(t^3K\ge2\), and hence
\[
 \tfrac12t^4H\le U\le t^4H,
 \qquad \tfrac12t^3K\le V\le t^3K.
\]
It follows from \(H\le K\le\sqrt{pH}\) that
\[
 \frac UV\le2t\frac HK\le2t,
 \qquad
 \frac V{\sqrt{pU}}
 \le\sqrt2\,t\frac K{\sqrt{pH}}\le\sqrt2\,t.
\]
The error divided by \(V\sqrt U\) is therefore at most
\[
 C_a\left(U^{-1/2}+\frac UV+\frac V{\sqrt{pU}}\right)
 \le \frac{C_a\sqrt2}{t^2\sqrt H}+\frac{c_a}{4}.
\]
Choose \(H_0=H_0(a)\) large enough that \(t^4H_0\ge2\) and
\(C_a\sqrt2/(t^2\sqrt{H_0})\le c_a/4\).
For \(H\ge H_0\), we obtain
\[
 |S_a(U,V;p)|\ge\frac{c_a}{2}V\sqrt U
 \ge\frac{c_at^5}{4\sqrt2}\,K\sqrt H.
\]

It remains to consider \(1\le H<H_0\). Take
\[
 U=1,
 \qquad V=\max\left(1,\left\lfloor\frac K{4\sqrt{aH}}\right\rfloor\right).
\]
Then \(1\le V\le K\) and \(V\ge K/(8\sqrt{aH})\).
If \(V=1\), the inner sum contains only \(k=0\).
If \(V\ge2\), then for every \(0\le k<V\),
\[
 0\le\frac{ak^2}{p}\le\frac{aV^2}{p}
 \le\frac{K^2}{16pH}\le\frac1{16}.
\]
Thus in both cases
\[
 \operatorname{Re}S_a(1,V;p)
 \ge V\cos(\pi/8)
 \ge\frac{\cos(\pi/8)}{8\sqrt a\,H_0}\,K\sqrt H.
\]
This proves the lower bound for all \(H\), and completes the proof.
\end{proof}

\section*{Acknowledgments}
Huixi Li is supported by the National Natural Science Foundation of China
(Grant No.~12561001).

OpenAI Codex (GPT-6) was used to develop the counterexample, the main term
and the proofs, to check calculations and references, and to draft the
manuscript.


\begin{thebibliography}{99}

\bibitem{BS}
N. Bag and I. E. Shparlinski, \href{https://doi.org/10.1016/j.jnt.2020.09.020}{\emph{Bounds of some double exponential sums}},
J. Number Theory \textbf{219} (2021), 228--236.

\bibitem{Baier}
S. Baier, \href{https://arxiv.org/abs/2609.21195v5}{\emph{The large sieve for square moduli under Hypothesis \(R^*\)}},
arXiv:2609.21195v5 (2026).

\bibitem{BC}
R. P. Bambah and S. Chowla, \href{https://insa.nic.in/writereaddata/UpLoadedFiles/PINSA/Vol13_1947_2_Art05.pdf}{\emph{On numbers which can be expressed as a sum of two squares}},
Proc. Nat. Inst. Sci. India \textbf{13} (1947), no.~2, 101--103.

\bibitem{Chan06}
T. H. Chan, \href{https://doi.org/10.4064/aa121-3-2}{\emph{Finding almost squares}},
Acta Arith. \textbf{121} (2006), no.~3, 221--232.

\bibitem{Chan11}
T. H. Chan, \href{https://doi.org/10.1112/S002557931000166X}{\emph{Distance between arithmetic progressions and perfect squares}},
Mathematika \textbf{57} (2011), no.~1, 41--49.

\bibitem{ChanPre}
T. H. Chan, \href{https://arxiv.org/abs/1801.01605}{\emph{Distance between arithmetic progressions and perfect squares}},
author's version with an addendum, arXiv:1801.01605 (2018).

\bibitem{DFI}
W. Duke, J. B. Friedlander, and H. Iwaniec, \href{https://doi.org/10.1007/s002220050135}{\emph{Bilinear forms with Kloosterman fractions}},
Invent. Math. \textbf{128} (1997), no.~1, 23--43.

\bibitem{DFIcorr}
W. Duke, J. B. Friedlander, and H. Iwaniec, \href{https://doi.org/10.1093/imrn/rnr240}{\emph{Erratum to \textup{\lq\lq}Corrections to: Weyl sums for quadratic roots\textup{\rq\rq}}},
Int. Math. Res. Not. IMRN (2012), no.~11, 2646--2648.

\bibitem{DKSZ}
A. Dunn, B. Kerr, I. E. Shparlinski, and A. Zaharescu, \href{https://doi.org/10.1016/j.aim.2020.107369}{\emph{Bilinear forms in Weyl sums for modular square roots and applications}},
Adv. Math. \textbf{375} (2020), 107369.

\bibitem{DZ}
A. Dunn and A. Zaharescu, \href{https://doi.org/10.4171/JEMS/1523}{\emph{The twisted second moment of modular half-integral weight \(L\)-functions}},
J. Eur. Math. Soc. \textbf{27} (2025), no.~1, 1--69.

\bibitem{FJK}
H. Fiedler, W. Jurkat, and O. K\"orner, \href{https://doi.org/10.4064/aa-32-2-129-146}{\emph{Asymptotic expansions of finite theta series}},
Acta Arith. \textbf{32} (1977), no.~2, 129--146.

\bibitem{FI}
J. B. Friedlander and H. Iwaniec, \href{https://doi.org/10.4153/CJM-1987-016-2}{\emph{On the distribution of the sequence \(n^2\theta\) \textup{(mod 1)}}},
Canad. J. Math. \textbf{39} (1987), no.~2, 338--344.

\bibitem{Heilbronn}
H. Heilbronn, \href{https://doi.org/10.1093/qmath/os-19.1.249}{\emph{On the distribution of the sequence \(n^2\theta\) \textup{(mod 1)}}},
Quart. J. Math. Oxford Ser. \textbf{19} (1948), 249--256.

\bibitem{Hooley}
C. Hooley, \href{https://doi.org/10.1515/crll.1978.303-304.21}{\emph{On the greatest prime factor of a cubic polynomial}},
J. Reine Angew. Math. \textbf{303/304} (1978), 21--50.

\bibitem{KSSZ}
B. Kerr, I. D. Shkredov, I. E. Shparlinski, and A. Zaharescu, \href{https://doi.org/10.1017/S1474748023000397}{\emph{Energy bounds for modular roots and their applications}},
J. Inst. Math. Jussieu \textbf{24} (2025), no.~5, 1765--1806.

\bibitem{Louvel}
B. Louvel, \href{https://doi.org/10.1007/s00605-011-0366-5}{\emph{The first moment of Sali\'e sums}},
Monatsh. Math. \textbf{168} (2012), nos.~3--4, 523--543.

\bibitem{Moore}
B. Moore, \href{https://doi.org/10.1007/s11139-019-00195-4}{\emph{A proof of the Landsberg--Schaar relation by finite methods}},
Ramanujan J. \textbf{53} (2020), 653--665.

\bibitem{Salie}
H. Sali\'e, \href{https://doi.org/10.1007/BF01180579}{\emph{\"Uber die Kloostermanschen Summen \(S(u,v;q)\)}},
Math. Z. \textbf{34} (1932), 91--109.

\bibitem{Shiu}
P. Shiu, \href{https://math.colgate.edu/~integers/t48/t48.pdf}{\emph{On a result of Bambah and Chowla}},
Integers \textbf{19} (2019), A48.

\bibitem{SSZ}
I. D. Shkredov, I. E. Shparlinski, and A. Zaharescu, \href{https://doi.org/10.1093/imrn/rnab220}{\emph{Bilinear forms with modular square roots and twisted second moments of half integral weight Dirichlet series}},
Int. Math. Res. Not. IMRN (2022), no.~22, 17431--17474.

\bibitem{SX}
I. E. Shparlinski and Y. Xiao, \href{https://doi.org/10.4153/S0008414X26102855}{\emph{Shifted bilinear sums of Sali\'e sums and the distribution of modular square roots of shifted primes}},
Canad. J. Math., accepted manuscript (2026), 1--39, doi:10.4153/S0008414X26102855.

\bibitem{Uchiyama}
S. Uchiyama, \href{https://hdl.handle.net/2115/56058}{\emph{On the distribution of integers representable as a sum of two \(h\)-th powers}},
J. Fac. Sci. Hokkaido Univ. Ser. I Math. \textbf{18} (1965), nos.~3--4, 124--127.

\bibitem{Zaharescu}
A. Zaharescu, \href{https://doi.org/10.1007/BF01884304}{\emph{Small values of \(n^2\alpha\) \textup{(mod 1)}}},
Invent. Math. \textbf{121} (1995), 379--388.

\end{thebibliography}
\end{document}